\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Online Algorithms and Competitive Analysis: Ski Rental, Paging (Marking, LRU, and FWF), and Tight Deterministic Lower Bounds in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{OnlineAlgorithms.lean}, namespace \texttt{OnlineAlgorithms}) of the foundational theory of deterministic online algorithms and competitive analysis. Working exclusively in Lean core over exact natural-number arithmetic---with no Mathlib dependencies, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i) a division-free framework for strict, asymptotic, and rational competitive ratios; (ii) the Ski Rental problem with buying cost $B \ge 1$ and unit daily rental cost, proving exact offline optimality $\mathrm{OPT}(T) = \min(T, B)$, exact $(2B - 1)/B$-competitiveness (hence strict $2$-competitiveness) of the deterministic break-even algorithm with exact tightness at $T = B$, an equivalence reducing every sequential deterministic online ski-rental algorithm to a threshold plan, a tight lower bound proving that every deterministic online algorithm suffers $B \cdot \mathrm{ALG}(T) \ge (2B - 1) \cdot \mathrm{OPT}(T)$ on some horizon $T \ge 1$ (ruling out every ratio strictly below $2 - 1/B$), unboundedness of never-buy, and exact $B$-competitiveness of always-buy; (iii) the paging (caching) problem of capacity $k \ge 1$, including offline optimality, canonical $k$-phase partitioning, and general offline lower bounds $\mathrm{OPT}(\sigma) \ge P - 1$ from any initial cache of size at most $k$ and $\mathrm{OPT}(\sigma) \ge P$ from an empty cache; (iv) upper bounds showing that every general marking algorithm and Least Recently Used (LRU) incur at most $k$ misses per phase---hence at most $k \cdot \mathrm{OPT}(\sigma) + k$ from any initial cache and strictly $k \cdot \mathrm{OPT}(\sigma)$ from an empty cache---together with a standalone LRU single-phase bound and strict $k$-competitiveness of Flush-When-Full (FWF) from an empty cache; (v) a tight deterministic lower bound against arbitrary stateful online paging algorithms over $k + 1$ pages via a cruel adversary and Belady's farthest-in-future upper bound, exhibiting sequences $\sigma$ of length $mk$ with $\mathrm{ALG}(\sigma) = mk$, $\mathrm{OPT}(\sigma) \le m$ (so $k \cdot \mathrm{OPT}(\sigma) \le \mathrm{ALG}(\sigma)$), and ruling out every asymptotic ratio strictly below $k$ for any additive constant; and (vi) explicit non-competitiveness separations for both LIFO and LFU (with persistent access frequencies) at $k = 2$. All 46 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (2 with no axioms, 4 using only \texttt{propext}, and 40 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Competitive analysis evaluates online algorithms---which must commit to irrevocable decisions without knowledge of future inputs---by comparing their cost against an omniscient offline optimum \cite{sleator1985,borodin1998}. Two paradigmatic problems anchor the subject: \emph{Ski Rental}, capturing the fundamental rent-or-buy trade-off \cite{karlin1988}, and \emph{Paging} (caching), capturing eviction decisions under bounded fast memory \cite{sleator1985,fiat1991}.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{OnlineAlgorithms.lean}, 2{,}430 lines, 110{,}732 bytes, namespace \texttt{OnlineAlgorithms}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 46 declarations are archived in \texttt{anc/verification.log}.

\paragraph{AI Disclosure.}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{OnlineAlgorithms.lean}) were generated by an AI assistant (Google Gemini, Antigravity) under the direction of the submitting contributor, Jaden Wong, who claims no human authorship (\texttt{no-human-author-claimed}). All mathematical claims stated in this paper correspond directly to machine-checked declarations compiled by Lean~4.37.1 with exit code~0, zero compiler warnings, zero \texttt{sorry}s, and no custom axioms, as documented verbatim in \texttt{anc/verification.log}. The PDF build was checked with Tectonic~0.16.9.

\section{Division-Free Competitive Ratio Framework}

To avoid floating-point rounding and partial division in Lean's core library, we express all competitive ratios as exact inequalities over $\mathbb{N}$. For cost functions $\mathrm{alg}, \mathrm{opt} : \alpha \to \mathbb{N}$:
\begin{itemize}
\item \emph{Strict $c$-competitiveness} (\texttt{IsCompetitive c alg opt}): $\forall \sigma,\; \mathrm{alg}(\sigma) \le c \cdot \mathrm{opt}(\sigma)$.
\item \emph{Asymptotic $c$-competitiveness} (\texttt{IsAsympCompetitive c $\alpha_0$ alg opt}): $\forall \sigma,\; \mathrm{alg}(\sigma) \le c \cdot \mathrm{opt}(\sigma) + \alpha_0$.
\item \emph{Rational $(p/q)$-competitiveness} (\texttt{IsRatioCompetitive p q alg opt}): $\forall \sigma,\; q \cdot \mathrm{alg}(\sigma) \le p \cdot \mathrm{opt}(\sigma)$.
\item \emph{Asymptotic rational $(p/q)$-competitiveness} (\texttt{IsAsympRatioCompetitive p q $\alpha_0$ alg opt}): $\forall \sigma,\; q \cdot \mathrm{alg}(\sigma) \le p \cdot \mathrm{opt}(\sigma) + q \cdot \alpha_0$.
\end{itemize}

The formalization establishes equivalence with integer ratios (\texttt{isCompetitive\_iff\_ratio}), monotonicity in both ratio and additive constant (\texttt{isCompetitive\_mono}, \texttt{isAsympCompetitive\_of\_strict}, \texttt{isAsympCompetitive\_mono}), multiplicative composition (\texttt{isCompetitive\_trans}), integer ceiling rounding (\texttt{isRatioCompetitive\_ceil}: $q \ge 1$ and $p \le c q$ imply strict $c$-competitiveness), and witness-based refutation lemmas (\texttt{not\_isRatioCompetitive\_of\_witness}, \texttt{not\_isAsympRatioCompetitive\_of\_gap}).

\section{Finite List, Deduplication, and Pigeonhole Utilities}

Section~2 of \texttt{OnlineAlgorithms.lean} develops constructive core-only utilities over arbitrary types with decidable equality: order-preserving duplicate removal \texttt{dedup} (\texttt{mem\_dedup}, \texttt{nodup\_dedup}, \texttt{dedup\_length\_le\_length}), the erasure-based cardinality bound (\texttt{length\_le\_of\_subset\_nodup}: if $X$ is duplicate-free and $X \subseteq Y$, then $|X| \le |Y|$), duplicate-free update bounds (\texttt{nodup\_cons\_erase}, \texttt{length\_cons\_erase\_of\_mem}), filter monotonicity (\texttt{filter\_length\_le\_of\_subset}), and an exhaustive duplicate-free enumeration \texttt{allFin n} of $\mathrm{Fin}\,n$ (\texttt{mem\_allFin}, \texttt{length\_allFin}, \texttt{nodup\_allFin}).

From \texttt{length\_le\_of\_subset\_nodup} and \texttt{allFin (k + 1)}, we derive:
\begin{itemize}
\item \textbf{Pigeonhole for missing pages} (\texttt{exists\_not\_mem\_fin}): any list $C$ over $\mathrm{Fin}(k+1)$ with $|C| \le k$ omits some page $p \notin C$. A deterministic selector \texttt{missingPage C} returns such a page (\texttt{missingPage\_not\_mem}).
\item \textbf{Exact complement after replacement} (\texttt{mem\_replace\_of\_ne}): if $C$ is duplicate-free of length $k$, $p \notin C$, and $q \in C$, then every $x \in \mathrm{Fin}(k+1)$ with $x \ne q$ lies in $p :: C.\mathrm{erase}\,q$.
\item \textbf{Next-occurrence indexing} (\texttt{nextPos}): gives the first index of $x$ in a list (or its length if absent), proved injective on distinct occurring elements (\texttt{nextPos\_ne\_of\_ne\_of\_mem}) and linked to prefixes (\texttt{mem\_take\_of\_nextPos\_lt}, \texttt{not\_mem\_take\_nextPos}).
\item \textbf{Finite argmax and well-ordering} (\texttt{exists\_argmax\_list}, \texttt{exists\_min\_nat}): used for Belady's farthest-in-future rule, offline optimal paging costs, and canonical online ski-rental thresholds.
\end{itemize}

\section{The Ski Rental Problem}

Fix a buying cost $B \in \mathbb{N}$ and unit rental cost $1$ per day. A threshold plan $\pi \in \mathrm{Option}\,\mathbb{N}$ prescribes either never buying (\texttt{none}) or renting for $d$ days and buying on day $d+1$ if the horizon $T$ exceeds $d$ (\texttt{some d}). Its exact cost is
\[
\mathrm{skiCost}(B, \pi, T) := \begin{cases}
T & \text{if } \pi = \mathrm{none},\\
T & \text{if } \pi = \mathrm{some}\,d \text{ and } T \le d,\\
d + B & \text{if } \pi = \mathrm{some}\,d \text{ and } T > d.
\end{cases}
\]
We prove that the offline optimum is exactly $\mathrm{OPT}_B(T) := \min(T, B)$: every plan satisfies $\min(T, B) \le \mathrm{skiCost}(B, \pi, T)$ (\texttt{skiOpt\_le\_skiCost}), and some plan attains equality (\texttt{exists\_skiPlan\_eq\_opt}).

To model genuinely online decisions without assuming a threshold representation a priori, we define a sequential deterministic online algorithm as a function $A : \mathbb{N} \to \mathrm{Bool}$ (\texttt{OnlineSkiAlg}), where $A(t)$ indicates whether to buy on day $t$ (if the trip has not ended). Its sequential cost \texttt{onlineSkiCost B A T} matches the cost of its canonical threshold \texttt{onlineSkiThreshold A} (the least $d$ with $A(d) = \mathrm{true}$, or \texttt{none} if no such $d$ exists) on every horizon $T$ (\texttt{onlineSkiCost\_eq\_skiCost}).

\begin{theorem}[Break-Even Algorithm and Tight Deterministic Lower Bound]
Let $B \ge 1$, and define the break-even plan $\pi^*_B := \mathrm{some}(B - 1)$.
\begin{enumerate}
\item \emph{Exact upper bound} (\texttt{breakEven\_exact\_ratio}, \texttt{breakEven\_two\_competitive}): For every $T \in \mathbb{N}$,
\[
B \cdot \mathrm{skiCost}(B, \pi^*_B, T) \le (2B - 1) \cdot \min(T, B),
\]
and hence $\pi^*_B$ is strictly $2$-competitive. Equality holds at $T = B$ (\texttt{breakEven\_tight\_witness}).
\item \emph{Tight lower bound} (\texttt{ski\_lower\_bound\_plan}, \texttt{ski\_lower\_bound\_online}): For every sequential deterministic algorithm $A : \mathbb{N} \to \mathrm{Bool}$, there exists a horizon $T \ge 1$ such that
\[
(2B - 1) \cdot \min(T, B) \le B \cdot \mathrm{onlineSkiCost}(B, A, T).
\]
Consequently, no deterministic online ski-rental algorithm is $(p/q)$-competitive whenever $pB < (2B - 1)q$ (\texttt{ski\_no\_better\_than\_ratio}), establishing minimax optimality of $\pi^*_B$ (\texttt{ski\_breakEven\_minimax\_optimal}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), if $T \le B - 1$ then $\mathrm{skiCost} = \mathrm{OPT} = T$ and $B \le 2B - 1$; if $T \ge B$ then $\mathrm{skiCost} = (B - 1) + B = 2B - 1$ and $\mathrm{OPT} = B$, giving equality. For~(2), reduce $A$ to its canonical threshold $\pi$ via \texttt{onlineSkiCost\_eq\_skiCost}. If $\pi = \mathrm{none}$, set $T = 2B$: then $\mathrm{OPT} = B$ and $\mathrm{alg} = 2B$, so $B(2B) \ge (2B - 1)B$. If $\pi = \mathrm{some}\,d$, set $T = d + 1$, giving $\mathrm{alg} = d + B$. When $d \ge B - 1$, $\mathrm{OPT} = B$ and $d + B \ge 2B - 1$. When $d \le B - 1$, $\mathrm{OPT} = d + 1$, and writing $B = k + 1$ yields the exact natural-number gap
\[
B(d + B) - (2B - 1)(d + 1) = k(k - d) \ge 0
\]
(\texttt{ski\_gap\_identity}).
\end{proof}

As contrasting extremes, we prove that never buying (\texttt{none}) fails asymptotic $c$-competitiveness for every $c, \alpha_0 \in \mathbb{N}$ (\texttt{neverBuy\_not\_asymp\_competitive}), while always buying (\texttt{some 0}) is exactly $B$-competitive with tightness at $T = 1$ (\texttt{alwaysBuy\_exact\_ratio}).

\section{Paging Model and \texorpdfstring{$k$}{k}-Phase Lower Bound}

Fix a cache capacity $k \in \mathbb{N}$ and a page universe $\alpha$ with decidable equality. A valid offline execution \texttt{ValidPagingTo k C C\_out $\sigma$ cost} records initial cache $C$, final cache $C_{\mathrm{out}}$, request sequence $\sigma$, and miss count $\mathrm{cost}$, using constructors \texttt{nil}, \texttt{hit} ($p \in C$, cost $+0$), \texttt{missLoad} ($p \notin C$, $|C| < k$, cost $+1$), and \texttt{missEvict} ($p \notin C$, $q \in C$, cache becomes $p :: C.\mathrm{erase}\,q$, cost $+1$). We define \texttt{ValidPaging k C $\sigma$ cost := $\exists C_{\mathrm{out}}$, ValidPagingTo k C C\_out $\sigma$ cost}.

Key structural properties proved in Section~4 include invariant preservation (\texttt{validPagingTo\_preserves\_inv}: \texttt{Nodup} and length $\le k$), reachable-set containment (\texttt{validPagingTo\_subset\_union}: every element of $C_{\mathrm{out}}$ lies in $C \cup \sigma$), additive splitting and concatenation (\texttt{validPagingTo\_append\_split}, \texttt{validPagingTo\_append}), the uncached-distinct lower bound (\texttt{validPagingTo\_ge\_uncached\_distinct}: miss count $\ge |\{x \in \mathrm{dedup}(\sigma) \mid x \notin C\}|$, yielding \texttt{validPaging\_empty\_ge\_distinct} when $C = []$), and existence and uniqueness of the offline optimum (\texttt{exists\_optPaging}, \texttt{optPaging\_eq\_of\_isOpt}) for any $k \ge 1$ and $|C| \le k$.

\begin{definition}[$k$-Phase Decomposition]
A list of phases $\mathrm{phs} = [\phi_1, \dots, \phi_P]$ satisfies \texttt{IsPhaseDecomp k phs} if every phase $\phi_i$ is nonempty, $|\mathrm{dedup}(\phi_i)| \le k$ (with equality for every $i < P$), and for each $i < P$ the first request $q_{i+1}$ of $\phi_{i+1}$ satisfies $q_{i+1} \notin \phi_i$. The greedy function \texttt{splitPhases k hk $\sigma$} (built on \texttt{takePhase}) produces a canonical decomposition flattening to $\sigma$ (\texttt{splitPhases\_flatten}, \texttt{splitPhases\_isPhaseDecomp}).
\end{definition}

\begin{theorem}[Offline Phase Lower Bounds]
Let $\mathrm{phs}$ satisfy \texttt{IsPhaseDecomp k phs} with $P = |\mathrm{phs}|$.
\begin{enumerate}
\item For any duplicate-free cache $C$ with $|C| \le k$ and any valid execution of cost $\mathrm{cost}$ on $\mathrm{phs}.\mathrm{flatten}$ starting at $C$, we have $P - 1 \le \mathrm{cost}$ (\texttt{opt\_ge\_phases\_sub\_one}, \texttt{opt\_ge\_splitPhases\_sub\_one}).
\item Starting from the empty cache $C = []$, every valid execution satisfies $P \le \mathrm{cost}$ (\texttt{opt\_ge\_phases\_of\_empty}, \texttt{opt\_ge\_splitPhases\_of\_empty}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), immediately after servicing the first request $q_i$ of phase $\phi_i = q_i :: t_i$, the cache $C_i$ contains $q_i$ and has size at most $k$. The sequence $t_i ++ [q_{i+1}]$ contains $q_{i+1}$ together with all $k - 1$ distinct pages of $\phi_i \setminus \{q_i\}$, so $\mathrm{dedup}(\phi_i) \cup \{q_{i+1}\}$ has size $k + 1 > |C_i|$. Hence \texttt{miss\_on\_phase\_transition} forces at least $1$ miss during $t_i ++ [q_{i+1}]$, leaving $q_{i+1}$ in the cache for the next phase. Induction across the $P - 1$ transitions (\texttt{opt\_ge\_phases\_aux}) yields $\mathrm{cost} \ge P - 1$.

For~(2), the case $P \le 1$ is immediate. For $P \ge 2$, the first phase $\phi_1$ contains $k \ge 1$ distinct pages all absent from $[]$, forcing at least $k$ misses (\texttt{validPagingTo\_ge\_uncached\_distinct}); moreover, by \texttt{validPagingTo\_subset\_union}, the cache after $\phi_1$ is contained in $\phi_1$ and thus omits $q_2$, forcing at least $1$ miss on $q_2$. Applying \texttt{opt\_ge\_phases\_aux} to the remaining $P - 1$ phases gives $\mathrm{cost} \ge k + 1 + (P - 2) = P + k - 1 \ge P$.
\end{proof}

\section{Upper Bounds: General Marking, LRU, and FWF}

\subsection{General Marking Algorithms}
The inductive relation \texttt{MarkingRun k C M C\_out M\_out $\sigma$ cost} models any deterministic or nondeterministic marking policy maintaining a cache $C$ and marked subset $M \subseteq C$: hits mark the requested page; misses with a free slot load and mark it; full misses with an unmarked page $q \in C \setminus M$ evict $q$ and mark the new page; and full misses when all cached pages are marked clear all marks, evict some $q \in C$, and begin a new phase with $M = [p]$. Every \texttt{MarkingRun} is valid (\texttt{markingRun\_valid}).

\begin{theorem}[$k$-Competitiveness of Marking Algorithms]
Let $k \ge 1$ and let $C$ be duplicate-free with $|C| \le k$. Every execution \texttt{MarkingRun k C [] C\_out M\_out $\sigma$ algCost} satisfies
\[
\mathrm{algCost} \le k \cdot |\mathrm{splitPhases}\,k\,\sigma|
\]
(\texttt{marking\_misses\_le\_k\_mul\_phases}). Consequently, for every valid offline execution of cost $\mathrm{optCost}$ on $\sigma$:
\begin{enumerate}
\item $\mathrm{algCost} \le k \cdot \mathrm{optCost} + k$ from any initial cache $C$ (\texttt{marking\_competitive}).
\item $\mathrm{algCost} \le k \cdot \mathrm{optCost}$ strictly from the empty cache $C = []$ (\texttt{marking\_competitive\_empty}).
\end{enumerate}
\end{theorem}
\begin{proof}
We prove the stronger invariant (\texttt{marking\_misses\_bound}) that from any valid state $(C, M)$ with $M \subseteq C$, the miss count on $\sigma$ is at most $(k - |M|) + k \cdot |\mathrm{splitPhases}\,k\,(\mathrm{takePhase}\,k\,M\,\sigma).2|$. Every hit or miss within the current phase preserves or increases $|M|$ by $1$ without increasing the remaining phase suffix (and each miss decreases $k - |M|$ by $1$). A reset occurs precisely when $p \notin M$ and $|M| = k$, matching the exact boundary condition of \texttt{takePhase}, after which $|M|$ resets to $1$ and the remaining budget is $(k - 1) + k(r - 1)$, absorbing the reset miss. Setting $M = []$ and combining with \texttt{opt\_ge\_splitPhases\_sub\_one} and \texttt{opt\_ge\_splitPhases\_of\_empty} gives~(1) and~(2).
\end{proof}

\subsection{Least Recently Used (LRU) and Flush-When-Full (FWF)}
LRU (\texttt{lruStep}, \texttt{lruCost}) keeps the cache in MRU-to-LRU order, moving any hit to the head and evicting the tail on a full miss. Partitioning the cache as $C = M ++ U$ (marked prefix before unmarked suffix), the tail always lies in $U$ whenever $U \ne []$ (\texttt{getLast\_of\_append\_ne\_nil}), and hits inside $M$ preserve both $|M|$ and membership in $M$ (\texttt{takePhase\_eq\_of\_mem\_iff}). Thus LRU obeys the same phase-aligned bound (\texttt{lru\_misses\_bound}, \texttt{lru\_misses\_le\_k\_mul\_phases}), yielding:
\begin{itemize}
\item $\mathrm{lruCost}(k, C, \sigma) \le k \cdot \mathrm{optCost} + k$ from any initial cache $C$ (\texttt{lru\_competitive});
\item $\mathrm{lruCost}(k, [], \sigma) \le k \cdot \mathrm{optCost}$ strictly from the empty cache (\texttt{lru\_competitive\_empty});
\item \textbf{Standalone single-phase bound} (\texttt{lru\_phase\_misses\_le\_k}): from \emph{any} prior cache state $C$ (regardless of history) and any sequence $\phi$ with $|\mathrm{dedup}(\phi)| \le k$, $\mathrm{lruCost}(k, C, \phi) \le k$.
\end{itemize}

Flush-When-Full (\texttt{fwfStep}, \texttt{fwfCost}) flushes the entire cache to $[p]$ on every full miss. Starting from the empty cache, every flush coincides exactly with a \texttt{splitPhases} boundary (\texttt{fwf\_misses\_bound\_empty\_aux}), giving $\mathrm{fwfCost}(k, [], \sigma) \le k \cdot |\mathrm{splitPhases}\,k\,\sigma|$ (\texttt{fwf\_misses\_le\_k\_mul\_phases\_empty}) and strict $k$-competitiveness $\mathrm{fwfCost}(k, [], \sigma) \le k \cdot \mathrm{optCost}$ (\texttt{fwf\_competitive\_empty}).

\section{Tight Deterministic Paging Lower Bound}

To capture arbitrary deterministic online paging algorithms---including arbitrary memory and history dependence---we define the structure \texttt{DetPagingAlg k $\alpha$} with an arbitrary state type \texttt{State}, initialization \texttt{init}, eviction function \texttt{evict} (required only to return some page in $C$ when $|C| = k$ and $p \notin C$), and transition \texttt{update}.

Over the $(k + 1)$-page universe $\mathrm{Fin}(k + 1)$, the cruel adversary \texttt{advSeq alg s C N} repeatedly emits \texttt{missingPage C}, a page absent from \texttt{alg}'s current cache. It produces a sequence of length $N$ (\texttt{advSeq\_length}) on which \texttt{alg} misses on every single request (\texttt{advSeq\_costFrom}: $\mathrm{cost} = N$).

\begin{lemma}[Belady's Farthest-in-Future Upper Bound]
Let $k \ge 1$. For every duplicate-free cache $C$ of length $k$ over $\mathrm{Fin}(k + 1)$ and every request sequence $\sigma$ over $\mathrm{Fin}(k + 1)$, there exists a valid offline execution of cost $\mathrm{opt}$ such that either $\mathrm{opt} = 0$ or $k(\mathrm{opt} - 1) + 1 \le |\sigma|$ (\texttt{belady\_bound}). In particular, whenever $|\sigma| = mk$, we have $\mathrm{opt} \le m$ (\texttt{belady\_bound\_mul}).
\end{lemma}
\begin{proof}
Induct on an upper bound on $|\sigma|$. If the head request $p$ is in $C$, serve it as a hit and recurse. If $p \notin C$, use \texttt{exists\_argmax\_list} to evict the page $q \in C$ maximizing $\mathrm{nextPos}(q, \mathrm{rest})$, forming $C' = p :: C.\mathrm{erase}\,q$. If $q \notin \mathrm{rest}$, then by \texttt{mem\_replace\_of\_ne} every page in $\mathrm{rest}$ lies in $C'$, giving total cost $1$. Otherwise let $i = \mathrm{nextPos}(q, \mathrm{rest}) < |\mathrm{rest}|$. Every page $x \in C.\mathrm{erase}\,q$ satisfies $\mathrm{nextPos}(x, \mathrm{rest}) < i$ (by maximality of $q$ and injectivity \texttt{nextPos\_ne\_of\_ne\_of\_mem}), so all $k - 1$ distinct pages of $C.\mathrm{erase}\,q$ appear in $\mathrm{rest}.\mathrm{take}\,i$, giving $i \ge k - 1$. Moreover, $q \notin \mathrm{rest}.\mathrm{take}\,i$, so every request in $\mathrm{rest}.\mathrm{take}\,i$ is a hit in $C'$. Recursing on $\mathrm{rest}.\mathrm{drop}\,i$ adds $1$ miss while advancing by $1 + i \ge k$ requests.
\end{proof}

\begin{theorem}[Tight Paging Lower Bound and Minimax Optimality of LRU]
Let $k \ge 1$, let \texttt{alg : DetPagingAlg k (Fin (k + 1))}, and let $C$ be a duplicate-free initial cache of length $k$.
\begin{enumerate}
\item For every $m \in \mathbb{N}$ (\texttt{paging\_lower\_bound}), there exist a sequence $\sigma$ of length $mk$ and optimal cost $\mathrm{opt}$ such that $\mathrm{alg.cost}(C, \sigma) = mk$, $\mathrm{opt} \le m$, $k \cdot \mathrm{opt} \le \mathrm{alg.cost}(C, \sigma)$, and $1 \le \mathrm{opt}$ whenever $1 \le m$.
\item For all $p, q, \alpha_0 \in \mathbb{N}$ with $p < kq$ (\texttt{paging\_no\_better\_than\_k}), there exist $\sigma$ and optimal cost $\mathrm{opt}$ such that $p \cdot \mathrm{opt} + q \cdot \alpha_0 < q \cdot \mathrm{alg.cost}(C, \sigma)$. Thus no deterministic online paging algorithm is asymptotically $(p/q)$-competitive for any $p/q < k$ and any additive constant $\alpha_0$.
\item Combining \texttt{lru\_competitive} with~(2), LRU achieves the exact optimal deterministic asymptotic competitive ratio $k$ (\texttt{lru\_is\_minimax\_optimal}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) takes $\sigma = \mathrm{advSeq}\,\mathrm{alg}\,(\mathrm{alg.init}\,C)\,C\,(mk)$ and applies \texttt{advSeq\_costFrom} and \texttt{belady\_bound\_mul}. For~(2), set $m = q\alpha_0 + 1$: since $p + 1 \le kq$ and $\mathrm{opt} \le m$, we have
\[
p \cdot \mathrm{opt} + q \alpha_0 < p m + m = (p + 1)m \le (kq)m = q(mk) = q \cdot \mathrm{alg.cost}(C, \sigma). \qedhere
\]
\end{proof}

\section{Separation: LIFO and LFU Are Not Competitive}

To contrast the optimal $k$-competitiveness of LRU and marking algorithms with classic non-competitive heuristics at $k = 2$ over $\mathrm{Fin}\,3$, we define both Last-In-First-Out (\texttt{lifoStep}, \texttt{lifoCost}) and Least-Frequently-Used with persistent access frequencies (\texttt{lfuStep}, \texttt{lfuCost}). Let $\mathrm{alt21}(m)$ be the alternating sequence $[2, 1, 2, 1, \dots]$ of length $2m$.

\begin{theorem}[Non-Competitiveness of LIFO and LFU]
For all constants $c, \alpha_0 \in \mathbb{N}$:
\begin{enumerate}
\item (\texttt{lifo\_not\_asymp\_competitive}) With initial cache $[1, 0]$ and $m = c + \alpha_0 + 1$, the sequence $\sigma = \mathrm{alt21}(m)$ satisfies $\mathrm{OPT}(\sigma) = 1$ while $\mathrm{lifoCost}(2, [1, 0], \sigma) = 2m > c \cdot \mathrm{OPT}(\sigma) + \alpha_0$.
\item (\texttt{lfu\_not\_asymp\_competitive}) With initial cache $[0, 1]$, initial unit frequencies, and $m = c + \alpha_0 + 1$, the sequence $\sigma = 0^{m+1} ++ \mathrm{alt21}(m)$ satisfies $\mathrm{OPT}(\sigma) = 1$ while $\mathrm{lfuCost}([0, 1], (\lambda \_.\,1), \sigma) = 2m > c \cdot \mathrm{OPT}(\sigma) + \alpha_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
For LIFO, page $0$ stays at the bottom while pages $1$ and $2$ alternate misses at every step (\texttt{lifo\_alt21\_cost}). For LFU, the prefix $0^{m+1}$ warms page~$0$ to frequency $m + 2$ (\texttt{lfu\_repeat\_hit}), ensuring that pages $1$ and $2$ always have strictly smaller frequency during $\mathrm{alt21}(m)$ and thrash for $2m$ consecutive misses (\texttt{lfu\_alt21\_thrash}). In both cases, offline OPT evicts $0$ on the first request to $2$ and hits every remaining request, achieving $\mathrm{OPT} = 1$.
\end{proof}

\section{Verification and Axiom Audit}

Running \texttt{/Users/jadenwong/.elan/bin/lean OnlineAlgorithms.lean} on Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release) terminates with exit code~0, zero warnings, zero errors, and zero occurrences of \texttt{sorryAx}. The full transcript recorded on \texttt{2026-12-26T14:17:59Z} is archived in \texttt{anc/verification.log}. Table~\ref{tab:axioms} summarizes the exact \texttt{\#print axioms} audit of all 46 declarations.

\begin{table}[ht]
\centering
\caption{Summary of \texttt{\#print axioms} audit in \texttt{anc/verification.log} (46 declarations total).}
\label{tab:axioms}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}r>{\raggedright\arraybackslash}p{0.64\textwidth}@{}}
\toprule
Axiom Set & Count & Audited Declarations \\
\midrule
None (empty) & 2 & \texttt{isCompetitive\_iff\_ratio}, \texttt{not\_isAsympRatioCompetitive\_of\_gap} \\
\addlinespace
\texttt{[propext]} & 4 & \texttt{isCompetitive\_trans}, \texttt{isRatioCompetitive\_ceil}, \texttt{skiOpt\_le\_skiCost}, \texttt{markingRun\_valid} \\
\addlinespace
\texttt{[propext,} \newline \texttt{Classical.choice,} \newline \texttt{Quot.sound]} & 40 &
\texttt{length\_le\_of\_subset\_nodup}, \texttt{exists\_not\_mem\_fin}, \texttt{mem\_replace\_of\_ne}, \texttt{nextPos\_ne\_of\_ne\_of\_mem}, \texttt{exists\_skiPlan\_eq\_opt}, \texttt{breakEven\_exact\_ratio}, \texttt{breakEven\_two\_competitive}, \texttt{breakEven\_tight\_witness}, \texttt{onlineSkiCost\_eq\_skiCost}, \texttt{ski\_lower\_bound\_plan}, \texttt{ski\_lower\_bound\_online}, \texttt{ski\_no\_better\_than\_ratio}, \texttt{ski\_breakEven\_minimax\_optimal}, \texttt{neverBuy\_not\_asymp\_competitive}, \texttt{alwaysBuy\_exact\_ratio}, \texttt{validPaging\_empty\_ge\_distinct}, \texttt{exists\_optPaging}, \texttt{splitPhases\_flatten}, \texttt{splitPhases\_isPhaseDecomp}, \texttt{opt\_ge\_phases\_sub\_one}, \texttt{opt\_ge\_splitPhases\_sub\_one}, \texttt{opt\_ge\_phases\_of\_empty}, \texttt{opt\_ge\_splitPhases\_of\_empty}, \texttt{marking\_misses\_le\_k\_mul\_phases}, \texttt{marking\_competitive}, \texttt{marking\_competitive\_empty}, \texttt{lru\_misses\_le\_k\_mul\_phases}, \texttt{lru\_competitive}, \texttt{lru\_competitive\_empty}, \texttt{lru\_phase\_misses\_le\_k}, \texttt{fwf\_misses\_le\_k\_mul\_phases\_empty}, \texttt{fwf\_competitive\_empty}, \texttt{advSeq\_costFrom}, \texttt{belady\_bound}, \texttt{belady\_bound\_mul}, \texttt{paging\_lower\_bound}, \texttt{paging\_no\_better\_than\_k}, \texttt{lru\_is\_minimax\_optimal}, \texttt{lifo\_not\_asymp\_competitive}, \texttt{lfu\_not\_asymp\_competitive} \\
\midrule
Total audited & 46 & 0 \texttt{sorryAx}, 0 custom axioms, 0 warnings \\
\bottomrule
\end{tabular}
\end{table}

\end{document}